\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{color}
\definecolor{ink}{rgb}{0.05,0.22,0.43}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Leaf closures near saddle-nodes and a coefficient bound for quadratic foliations},
 pdfauthor={Nuutti Kuosa},pdfsubject={Holomorphic foliations on complex surfaces},
 pdfkeywords={saddle-node, leaf closure, exceptional minimal set, quadratic foliation}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\F}{\mathcal F}
\newcommand{\Sing}{\operatorname{Sing}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\LC}{\mathrm{LC}}
\newcommand{\eps}{\varepsilon}
\title{Leaf closures near saddle-nodes and a\\coefficient bound for quadratic foliations}
\author{Nuutti Kuosa}
\date{}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    {\LARGE \@title\par}
    \vspace{.8em}
    {\large \@author\par}
  \end{center}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
Near an isolated saddle-node of a holomorphic vector field on a complex
surface, we find a single neighborhood with the following property.
For every sufficiently close holomorphic generator, each local leaf
meeting the neighborhood accumulates at a zero in a prescribed larger
chart. The perturbations need not belong to a fixed analytic unfolding.
The proof controls a relative error through successive collisions of
zeros of a one-variable holomorphic function. On the projective plane
this gives two openness results for the absence of exceptional minimal
sets. The first uses chains of separatrices at saddles with negative
real eigenvalue ratio. The second applies to a reduced irreducible
invariant algebraic curve when each foliation singularity on the
curve has at least one nonzero eigenvalue. Fix any neighborhood of
these singularities. For every sufficiently close foliation, each
regular leaf accumulates at a singularity in that neighborhood, even
if the curve is no longer invariant.
For a family of quadratic foliations parametrized by a monic quintic
and a free coefficient, we obtain a sufficient bound on that coefficient
with an unspecified absolute constant.
It is uniform through root collisions and exploits cancellations that
allow some of the other coefficients to grow superlinearly.
\end{abstract}

\section{Introduction and results}\label{sec:intro}

A regular leaf is a full complex leaf, and closures are taken in the
ordinary topology. Write $(\LC)$ for the property
\[
 \overline L\cap\Sing(\F)\ne\varnothing
 \quad\text{for every regular leaf }L\text{ of }\F .
\]
Following Camacho, Langevin asks whether every holomorphic foliation
on the complex projective plane $\PP^2$ satisfies $(\LC)$
\cite[B.2.1]{Lang}. He formulates the obstruction in
\cite[B.2.2]{Lang} as the existence of an exceptional minimal set.
Indeed, a foliation fails $(\LC)$ precisely when its regular locus
contains a nonempty compact saturated set. The closure of a leaf is
saturated at regular points by the flow-box theorem, and a compact
saturated set in the regular locus contains a minimal one by compactness.
By Chow's theorem a compact regular leaf would be an invariant
algebraic curve without foliation singularities, impossible by
Lemma~\ref{lem:curve}. Thus a minimal set in the regular locus is
exceptional. We study persistence of $(\LC)$ and give a region in
coefficient space where it holds.

\subsection{Local exclusion}
Let $B$ be a coordinate neighborhood on a complex surface. We use
holomorphic vector fields on $B$ with isolated zeros, endowed with
locally uniform convergence in the same coordinates. A local leaf
means a leaf of the restriction to $B$ with the zeros removed.
A locally saturated set contains the local leaves through its points.

\begin{theorem}[Uniform exclusion at a saddle-node]\label{th:local}
Let $V_0$ have an isolated zero $p\in B$ with eigenvalues $0,\lambda$,
where $\lambda\ne0$. There exist an open neighborhood $U$ of $p$,
with $\overline U\subset B$ compact, and a neighborhood $\mathcal V$
of $V_0$ such that, for every $V\in\mathcal V$, the closure in $B$
of every local leaf of $V$ meeting $U$ contains a zero of $V$ in $B$.
Equivalently, every locally saturated subset of $B$ that is relatively
closed in $B$ and disjoint from the zeros of $V$ misses $U$.
\end{theorem}

The chart may be chosen arbitrarily small at the outset.
The same $U$ works for all the generators and all the sets in the
statement. Relative closedness in the whole chart matters. For
$(u^2,-v)$ on a bidisk the punctured axis $v=0$, $u\ne0$, is closed
in the regular locus and meets every neighborhood of the origin.
The theorem allows arbitrary splitting of the original zero.
It gives no prescribed choice of the zero in the closure.

\subsection{Consequences on the projective plane}

We consider fixed-degree foliations with isolated singularities and
the usual coefficient topology. We take local generators without a
common nonunit factor. A singularity is in the \emph{Poincar\'e domain} if
the closed segment between its two eigenvalues misses zero.
We use \emph{saddle-node} as in Theorem~\ref{th:local}, with any
finite local multiplicity. Both conditions are unchanged on multiplying
a generator by a holomorphic unit. When at least one eigenvalue is
nonzero, the only remaining case is a nondegenerate singularity
with negative real eigenvalue ratio.

For a foliation $\F_0$ let $E_0$ consist of its Poincar\'e points
and saddle-nodes. Given $E_k$, form $E_{k+1}$ by adjoining every
nondegenerate singularity $q$ of negative real eigenvalue ratio for
which some smooth local analytic separatrix lies, off $q$, in a
global leaf whose closure meets $E_k$. Write $E=\bigcup_{k\ge0}E_k$.
The construction stops after finitely many steps. Only one such
separatrix is needed at each step.

\begin{theorem}[Persistence]\label{th:open}
A foliation $\F_0$ on $\PP^2$ has a neighborhood in which every
foliation satisfies $(\LC)$ in either of the following situations.
\begin{enumerate}
\item $\F_0$ satisfies $(\LC)$ and $E=\Sing(\F_0)$.
\item $\F_0$ admits a reduced irreducible invariant algebraic curve
$C$ such that at every foliation singularity on $C$ at least one
eigenvalue is nonzero.
\end{enumerate}
In (1) the chains are required only for $\F_0$. For instance,
consider a real foliation whose only singularity outside $E_0$
is a real saddle with eigenvalues of opposite signs. The chain
condition holds if one real separatrix tends to a point of $E_0$
in either time direction. In the second case
the nearby foliations need not preserve $C$.
More precisely, in \textup{(2)}, given any open
$U\supset C\cap\Sing(\F_0)$, there is a neighborhood $\mathcal N_U$
of $\F_0$ such that for every $\F\in\mathcal N_U$ and every regular
leaf $L$ of $\F$ one has
\[
             \overline L\cap\Sing(\F)\cap U\ne\varnothing .
\]
There is no extra condition on the singularities off $C$.
\end{theorem}

Under both hypotheses of (1), namely $(\LC)$ and
$E=\Sing(\F_0)$, one has $E_1=E$ for $\F_0$.
One can also locate a singularity in each closure.
For any open set $U$ containing $E_0$, every regular leaf of every
sufficiently close foliation accumulates at a singularity in $U$
(Proposition~\ref{prop:target}). The point can depend on the leaf.
No type is prescribed for a zero arising from a split saddle-node.

\subsection{The coefficient bound}

A homogeneous triple $Q(X)$ of quadratics defines a projective
direction by its class modulo $\C X$ at $[X]$. Singularities occur
where $Q(X)$ is proportional to $X$. Consider complex coefficients and
\begin{equation}\label{eq:family}
\begin{aligned}
 \Gamma &=rs-rz+sz,\\
 H_0 &=-ar^2+bs^2+\ell_0rz+m_0sz+nz^2,\\
 Q_c(r,s,z)&=\bigl(z(r+z),\,z^2,\, H_0+c\Gamma\bigr).
\end{aligned}
\end{equation}
Thus the final $rz$ and $sz$ coefficients are $\ell_0-c$ and $m_0+c$.
Put
\begin{equation}\label{eq:weight}
 D=\max\{1,\ |b-a|,\ |a|^{3/4},\ |\ell_0+m_0|^{3/2},\
                         |\ell_0|,\ |n|^3\}.
\end{equation}

\begin{theorem}[Large coefficient]\label{th:bound}
There is an absolute constant $C_*>0$ such that whenever
\[
                              |c|> C_*D ,
\]
the triple \eqref{eq:family} defines a degree two foliation with
isolated singularities on $\PP^2$ satisfying $(\LC)$.
\end{theorem}

The five coefficients of $H_0$ are affine coordinates on the space
of monic quintics. Section~\ref{sec:application} identifies the
quintic by restriction to $\Gamma=0$. The bound holds uniformly on
compact sets of quintics, including collisions at the two points of
the conic on $z=0$. It also applies to certain unbounded families.
For example it applies when $c\to+\infty$, $a=b=c^{6/5}$ and
$\ell_0=m_0=n=0$. The constant is existential. The bound is
sufficient, and we draw no conclusion from its failure.

\subsection{Relation to earlier work}

Camacho and Rosas \cite[Lemma~15]{CRo} study accumulation near a
fixed saddle-node. The closest comparison for a varying field is
the sector construction of Rousseau and Teyssier
\cite[Theorems~4.12 and~6.4, Definition~4.15(1), (6.3)]{RT}.
In a fixed generic analytic unfolding on the simple-root locus,
the parameter cover is finite. Away from the roots, the sectors
cover the slow disk and provide leafwise paths to singular points.
One takes the minimum of the finitely many transverse radii.
If the slow coordinate is a root, the invariant strong fiber
gives the same conclusion. In \cite[\S12.2, p.~54]{RT} the authors
also explain how the construction of paths extends to the
discriminant in their unfolding setting.
Our question concerns one neighborhood in the space of holomorphic
generators without first specifying an analytic parameter family.
We give a direct proof that treats all relative rates of collision.
Section~\ref{sec:comparison} makes the overlap with the unfolding
theory explicit for the quadratic application.

The use of complex time for polynomial vector fields and the analysis
of clusters on several scales have precedents in Rib\'on's work
\cite[\S\S5.3--5.4, Propositions~5.1--5.3]{Rib}.
We include the polynomial argument to specify the allowed angles
and the starting point. The estimate used in passing between scales
is relative to the vanishing field. Its error can depend on the
other coordinate throughout the motion.

For the projective problem, Camacho, Lins Neto and Sad
\cite[Proposition~3]{CLS} proved openness when all singularities
have nonreal eigenvalue ratios.
Corr\^ea and Reis \cite[Theorem~1]{CRe} use hyperbolic singularities
and a compact test curve disjoint from the singularities to preserve
lower bounds for the number of singularities in leaf closures.
Their Lemma~5 gives the intersection property used below even for
curves through singularities. Camacho and Rosas
\cite[Definition~11, Proposition~12 and Lemmas~14 and~16]{CRo}
use approximation chains of invariant components for a fixed
foliation. Our chains use incidences of leaf closures with singular
points. We propagate exclusion in a Hausdorff limit for varying
foliations. In
Theorem~\ref{th:open}(1) saddle-nodes may split and separatrix
connections may break. The fixed-foliation observation for
an invariant algebraic curve is classical, see
\cite[Problem~5.1]{DS}. Part~(2) concerns the entire coefficient
neighborhood, including perturbations for which the given curve
ceases to be invariant.

The limit in the proof of Theorem~\ref{th:bound} is the fourth
one-singularity model of Cerveau, D\'eserti, Garba Belko and Meziani
\cite[Theorem~1]{CDGM}. The assertion for that individual model
is from \cite[Theorem~1]{K}. We give a short proof in
Appendix~\ref{sec:limit} to separate this input from the persistence
argument. None of our results uses the general assertion of
\cite[Theorem~1]{Iv}. For a discussion of its proof see
\cite[Appendix~A]{K}. We do not settle the general plane question.

\clearpage
\section{Complex time and colliding zeros}\label{sec:roots}

We first select an angle for one polynomial. Then we allow the zeros
to split and the equation to depend on a further state variable.
All the times below are real, with the complex direction written
as a factor in the vector field.

\begin{lemma}[Choice of a direction]\label{lem:angle}
Let $A$ be a polynomial of degree $k\ge2$ and $A(x_0)\ne0$.
In any open interval of angles there is a $\theta$ for which
\[
           \dot x=e^{i\theta}A(x),\qquad x(0)=x_0
\]
exists for all positive time and tends to a finite zero $\alpha$.
If $\alpha$ is simple, then $\re(e^{i\theta}A'(\alpha))<0$.
If it is multiple, then $\re Z(x(t))\to+\infty$ in the
coordinate \eqref{eq:timecoord} below.
\end{lemma}

\begin{proof}
On the sphere punctured at the finite zeros, the time form
$\omega=dx/A(x)$ is holomorphic, of order $k-2$ at infinity.
Its periods form a countable group. Integrals from $x_0$ to
infinity form a coset of this group. Avoid the arguments of all
nonzero numbers in both sets and the finitely many directions
giving a purely imaginary eigenvalue at any simple zero.

Along an orbit the integral increases by $e^{i\theta}$ times
elapsed time. This rules out a periodic orbit. Near infinity the
form has a single-valued primitive, of order $k-1$ after subtraction
of its value at infinity. A trajectory tending to infinity at one
end takes only finite original time there, by evaluating the primitive
on its tail. In particular a trajectory from $x_0$ to infinity
would give a forbidden integral. A trajectory from infinity back
to infinity would give a forbidden nonzero period. In either case
one can replace each tail by a short path to infinity in the
primitive disk. A finite maximal forward time would force departure
from every compact subset of $\C$, by a common short existence
time on each compact set. This proves forward existence.

To see that a finite zero is accumulated, multiply the field by
$(1+|x|^2)^{-(k-1)}$. This preserves the oriented trajectories
in the plane and gives a smooth field on the sphere. In $y=1/x$
its leading term is $-e^{i\theta}a_k y\bar y^{k-1}$, with $a_k$
the leading coefficient of $A$. Infinity is an isolated equilibrium
also for $k=2$. If the forward limit set contained no finite zero,
we could delete any finite zero and apply the planar
Poincar\'e--Bendixson theorem to a tail with compact closure in
the resulting plane \cite[\S4]{IT}. In the version allowing
finitely many equilibria, the alternatives here are a periodic orbit,
convergence to infinity, or a limit set containing a connection from
infinity to itself. These are impossible. If $s$ denotes the new
time and $t$ the original one, $ds/dt=(1+|x|^2)^{k-1}\ge1$, so
the complete forward trajectory has the same limit set in both
times. A tail converging to infinity takes finite original time by
the primitive there, and a connection between two such ends gives
the excluded period.

At a simple accumulation zero a small disk is strictly attracting
or repelling. Repulsion prevents forward accumulation, and attraction
gives convergence. At a zero of multiplicity $m\ge2$ write
$A(x)=(x-\alpha)^m(a+O(x-\alpha))$, $a\ne0$, and put
\begin{equation}\label{eq:timecoord}
       Z=\frac{(x-\alpha)^{1-m}}{(1-m)e^{i\theta}a}.
\end{equation}
In a punctured disk missing $x_0$ we have $|\dot Z-1|\le1/4$.
Arbitrarily large values of $|Z|$ occur. At such a time, reset
the clock to zero. If $\re Z(0)\ge0$, integration gives
\[
 |Z(t)|\ge |Z(0)+t|-t/4
          \ge (1/\sqrt2-1/4)(|Z(0)|+t),\qquad t\ge0,
\]
as long as the orbit stays in the disk. For sufficiently large
$|Z(0)|$ this prevents exit. If $\re Z(0)<0$ the same estimate
holds backwards, with $|t|$ in place of $t$, and would place the
original point $x_0$ inside the disk. Thus the orbit converges
to $\alpha$ and $\re Z\to+\infty$.
\end{proof}

\subsection{A relative estimate through successive collisions}

Write $I=(-\pi/3,\pi/3)$. For each $j$ consider a set of states
with projection $x$ to the complex plane. A piece is an allowed
evolution of the full state at a fixed angle, starting at time zero
or at a restart. A piece may be stopped at any finite time of its
evolution. The resulting full state is the initial state for the
next piece. Reachability in a disk requires the entire projected
history from the initial state to stay in that disk.

\begin{lemma}[Successive rescalings]\label{lem:split}
Let $L_j$ be holomorphic on disks about zero with radii tending to
infinity, converging locally uniformly to a polynomial $A$ of degree
$k\ge2$. Suppose the initial projections satisfy $x_j\to x_0$,
$A(x_0)\ne0$. Assume that on constant-angle pieces the projections
are continuously differentiable and satisfy
\begin{equation}\label{eq:relative}
            \dot x=e^{i\theta} L_j(x)(1+\delta_j),\qquad \theta\in I.
\end{equation}
The following assumptions are required on each fixed disk $|x|\le B$
containing the starting points, for all sufficiently large $j$.
\begin{enumerate}
\item From the initial state and from every state reached after any
finite sequence of pieces in the disk, every angle in $I$ is
available. Following it is possible up to exit from the disk or
arrival at a zero, with continuation for all finite times in the
absence of either event.
\item On all such pieces $|\delta_j|\le\eta_j(B)\to0$, uniformly
in state, elapsed time and angle, including arbitrarily close to zeros.
\end{enumerate}
There are a subsequence and a fixed disk such that for every
sufficiently large index of this subsequence a path made of finitely
many allowed pieces of \eqref{eq:relative} stays in the disk in
projection and its projection tends to a zero of $L_j$.
Arrival at a zero counts as success, including convergence of the
projection to the zero at a finite terminal time.
\end{lemma}

\begin{proof}
Choose the angle and orbit of Lemma~\ref{lem:angle}. Fix a disk
containing this orbit and its limit in its interior, with room for
a small disk about the limit $\alpha$. On any fixed finite time
interval, the projected perturbed solution with this angle follows
the orbit with error $o(1)$. Indeed the difference of the right
side of \eqref{eq:relative} from $e^{i\theta}A(x)$ tends uniformly
to zero there, and $A$ is Lipschitz on the disk. Gronwall's
inequality up to first exit then prevents exit on the chosen interval.
We only use this comparison for times fixed before choosing $j$.
At this or any later stage, if infinitely many indices reach a zero
before leaving the disk, take that subsequence. Otherwise discard
those finitely many indices.

If $\alpha$ is simple, its continuing zero $\alpha_j$ is unique
nearby. The real part of
\[
 e^{i\theta}(1+\delta_j)L_j(x)/(x-\alpha_j)
\]
is bounded above by a strictly negative constant on a small disk
about $\alpha_j$, for large $j$. Indeed, $L_j(x)/(x-\alpha_j)$
converges uniformly there after removal of the singularity, and the
relative errors tend uniformly to zero.
The comparison brings the trajectory into this disk. Exponential
contraction gives the claim, with the very angle already chosen.

Suppose $\alpha$ has multiplicity $m\ge2$. In a fixed small disk
write
\[
 L_j(x)=U_j(x)\prod_{\nu=1}^m(x-\alpha_{j,\nu}),\qquad
 U_j\longrightarrow U,\qquad U(\alpha)=a\ne0 .
\]
Indeed Rouch\'e's theorem counts the roots with multiplicities and
they all tend to $\alpha$. The quotients converge on the boundary,
hence throughout by the maximum principle. Let $\beta_j$ be the mean
of these roots and $\rho_j=\max_\nu|\alpha_{j,\nu}-\beta_j|$.
Pass to a subsequence with $\rho_j=0$ throughout or $\rho_j>0$ throughout.

For $R\rho_j\le |x-\beta_j|\le r$, $x\ne \beta_j$, set
\[
 Z_j=\frac{(x-\beta_j)^{1-m}}{(1-m)e^{i\theta}a},
 \qquad
 \dot Z_j=(1+\delta_j)\frac{U_j(x)}a
       \prod_{\nu=1}^m\left(1-\frac{\alpha_{j,\nu}-\beta_j}{x-\beta_j}\right).
\]
Choose $R>1$ sufficiently large, then $r>0$ sufficiently small,
and finally $j$ sufficiently large to obtain $|\dot Z_j-1|\le1/4$.
The product differs from one by $O_m(R^{-1})$. On the outer
boundary $|Z_j|=K=r^{1-m}/((m-1)|a|)$. At some fixed finite
time the limiting trajectory has $\re Z>2K$ in \eqref{eq:timecoord}
and is still distinct from $\alpha$. At that time the perturbed
projection is in the annulus and $\re Z_j>K$, for large $j$.
It cannot return to the outer boundary. For $\rho_j=0$ this proves
convergence to $\beta_j$. For $\rho_j>0$, the bound
$\re\dot Z_j\ge3/4$ forces arrival at the inner boundary in finite
time for each fixed $j$, since $Z_j$ is bounded on that annulus.

At that arrival time $t_j$ set $y=(x-\beta_j)/\rho_j$ and
$\tau=\rho_j^{m-1}(t-t_j)$. In the new equation the relative error
is unchanged and the holomorphic factor is
\[
 U_j(\beta_j+\rho_j y)\prod_{\nu=1}^m
                   \left(y-\frac{\alpha_{j,\nu}-\beta_j}{\rho_j}\right).
\]
The normalized roots have sum zero and maximum modulus one.
After extraction they converge, and the limit polynomial of degree
$m$ has at least two distinct roots. Extract also a limit of the
initial points on $|y|=R$. It is regular. Each fixed disk in $y$
maps inside the preceding disk for large $j$. The entire projected
history, including the part before the restart, stays in the original
$x$-disk. Only the part from the restart onward needs to stay in
the new disk. Thus both assumptions apply there, even if $t_j$
tends to infinity.

Apply Lemma~\ref{lem:angle} again. The multiplicity of the newly
selected zero is strictly less than $m$. Repeating therefore takes
only finitely many extractions and angle choices. Every fixed disk
used at a later stage maps into the preceding one for sufficiently
large indices. The first disk thus suffices, and convergence in
the last coordinates gives convergence for each fixed member of
the final subsequence in the original coordinates.
\end{proof}

\section{Uniform exclusion near the zero}\label{sec:local}

The main step is to reach a region where the transverse displacement
is controlled by the absolute value of the slow component, even at
a cluster of zeros. We first record the device that lets us choose
a starting point on the side of a box.

\begin{lemma}[Time sector]\label{lem:sector}
Let $W$ be holomorphic near a compact set $K$ in a coordinate chart.
Fix $0<\beta<\pi/2$. If for every $|\theta|<\beta$ the forward
trajectory of $e^{i\theta}W$ from the same point stays in $K$,
then $K$ contains a zero of $W$.
\end{lemma}

\begin{proof}
For $t$ in $|\arg t|<\beta$, solve $dY/ds=tW(Y)$ from the given
point along $0\le s\le1$ and put $f(t)=Y(1)$. The hypothesis gives
existence, and holomorphic dependence along this compact time interval
gives holomorphy near every such $t$. These values agree wherever
defined by uniqueness along the segment. Near zero this is the usual
complex flow, so $f'(t)=W(f(t))$ throughout the sector by the identity
theorem. Disks of radius $t\sin(\beta)/2$ around positive $t$ lie
inside the sector. Boundedness and Cauchy's estimate imply
$\|f'(t)\|=O(1/t)$. Take a limit point in $K$.
\end{proof}

\subsection{Coordinates and the choice of scale}

\begin{proof}[Proof of Theorem~\ref{th:local}]
It suffices to prove the assertion for relatively closed sets, by
saturation of the closure of a local leaf at regular points. Conversely
such a set contains the relative closure of each of its leaves.
If the assertion fails, metrizability of the compact-open topology
gives $V_j\to V_0$, sets $M_j$ relatively closed in $B$, locally
saturated for $V_j$ and containing no zero of $V_j$, and points
$p_j\in M_j$ tending to $p$. All boxes used below are compactly
contained in $B$. In particular their closed intersections with
$M_j$ are compact.

By one linear coordinate change and a common nonzero constant
multiplier take $p=0$ and the linear part of $V_0$ to be $(0,-v)$
in coordinates $(u,v)$. Write $V_j=(F_j,G_j)$.
Since $G_{0,v}(0)=-1$, solve $G_0=0$ as $v=\psi_0(u)$ on a
small disk. On a smaller closed disk, Rouch\'e's theorem on
circles of any sufficiently small fixed radius about $\psi_0(u)$
gives unique simple zeros $v=\psi_j(u)$ of $G_j$ for large $j$.
These graphs are holomorphic and converge uniformly to $\psi_0$.
Cauchy's estimates give convergence of all fixed derivatives
on smaller disks. Set
\[
 E=v-\psi_j(u),\qquad h_j(u)=F_j(u,\psi_j(u)).
\]
This is a coordinate change with Jacobian determinant one. The
graph used to define it need not be invariant. Since $\psi_0(0)=
\psi_0'(0)=0$ and the zero is isolated,
\[
                 h_0(u)=a u^k+O(u^{k+1}),\qquad k\ge2,\quad a\ne0 .
\]
Choose $\sigma_j\to0$ bounding $1/j$, the norm of $p_j$ in
$(u,E)$, and the $C^2$ differences of the fields, graphs and $h_j$
from their limits on fixed smaller compact neighborhoods.
With $r=r_j=\sigma_j^{1/(k+3)}$ the differences are $o(r^{k+2})$
and $p_j$ lies in $|u|,|E|<r/2$ for large $j$. In particular
\begin{equation}\label{eq:hj}
      L_j(x)=r^{-k} h_j(rx)\longrightarrow ax^k
              \quad\text{locally uniformly in }\C .
\end{equation}
On a small fixed disk $h_j$ has $k$ zeros counted with multiplicity.
By applying Rouch\'e's theorem also to \eqref{eq:hj} on every
fixed circle centered at zero, all these zeros are $o(r)$ from zero.

For every fixed $B_1\ge2$, on $|u|\le B_1r$, $|E|\le2r$ the
unrotated field satisfies
\begin{equation}\label{eq:box}
\begin{aligned}
 \dot u&=h_j(u)+b_j(u,E)E,
        & |b_j|&\le C_{B_1} r,\\
 \dot E&=(-1+d_j(u,E))E-\psi_j'(u)\dot u,
        & |d_j|+|\psi_j'|&\le C_{B_1} r,\\
 |h_j|&\le C_{B_1} r^k,
        & |h_j'|&\le C_{B_1}r^{k-1}.
\end{aligned}
\end{equation}
The first two estimates follow by taking differences in $v$ from
the graph and using $F_{0,v}(0)=0$, $G_{0,v}(0)=-1$. The last
line follows from the Taylor expansion and our choice of $r$.
Constants can depend on the fixed disk, independently of $j$.

\medskip\noindent\textit{Reaching the side and contracting transversely.}
On $|E|=r$, $|u|\le r$, the fields $e^{i\theta}V_j$, $\theta\in I$,
point strictly inward. Indeed the derivative of $|E|$ is at most
$(-1/2+O(r))r+O(r^{k+1})$. If $M_j$ missed the side
$|u|=r$, $|E|\le r$, all these flows starting at $p_j$ would remain
for all forward time in the intersection of $M_j$ with the closed box.
Saturation keeps them in $M_j$, and compactness guarantees continuation.
Lemma~\ref{lem:sector}, for this fixed $j$ in its own coordinates,
would give a forbidden zero. Hence we can start afresh at a side
point in $M_j$.

Follow the unrotated field there. While $|u|,|E|\le2r$,
\eqref{eq:box} gives the upper right derivative estimate
$D^+|E|\le-|E|/2+Cr^{k+1}$. Integrating both components gives
\[
 |E(t)|\le r e^{-t/2}+Cr^{k+1},\qquad
 |u(t)-u(0)|\le C(r^k t+r^2).
\]
For $0\le t\le T=2(k+1)\log(1/r)$ the last bound is $o(r)$,
so first exit is impossible. At $T$,
\[
 \frac{|u(T)|}{r}\longrightarrow1,\qquad
 |E(T)|=O(r^{k+1}),\qquad
 r^{-k}|h_j(u(T))|\longrightarrow|a|.
\]
In particular $|E(T)|<|h_j(u(T))|$.

\medskip\noindent\textit{A relative bound for the rest of the path.}
Allow all angles in $I$ from now on. Up to exit from $|u|\le B_1r$,
the tube
\begin{equation}\label{eq:tube}
                             |E|\le |h_j(u)|
\end{equation}
is forward invariant along these paths for large $j$. On its
boundary in $M_j$ we have $h_j\ne0$, since otherwise $E=0$ as
well and the full field vanishes. At that boundary
\[
 \frac{d}{dt}|E|\le(-1/2+C_{B_1}r)|h_j|,\qquad
 \left|\frac{d}{dt}|h_j(u)|\right|\le C_{B_1} r^{k-1}|h_j|.
\]
Here the entire vector field in \eqref{eq:box} has been rotated,
so $|\dot u|\le(1+C_{B_1}r)|h_j|$ on the boundary. Both moduli
are differentiable there. Since $\cos\theta\ge1/2$, the derivative
of $|E|-|h_j|$ is strictly negative there for every allowed angle,
precluding outward crossing on each piece. The tube lies
inside $|E|\le2r$. Thus each allowed angle can be started at every
reached state after any finite succession of changes. For fixed $j$
compactness of the intersection with $M_j$ gives continuation while
the projection stays in the disk.

Set $x=u/r$ and $\tau=r^{k-1}(t-T)$. On each piece,
\[
 \frac{dx}{d\tau}=e^{i\theta}L_j(x)(1+\delta_j),\qquad
 \delta_j=b_j(u,E)\frac{E}{h_j(u)},\qquad |\delta_j|\le C_{B_1}r .
\]
The bound holds for all elapsed times and all states in the tube
on the given disk that belong to $M_j$. At such states $h_j(u)$
cannot vanish by \eqref{eq:tube} and the exclusion of zeros from $M_j$.
Pass to a subsequence so that $u(T)/r$ converges on
the unit circle. This is a regular initial point for $ax^k$.
The estimates hold for each fixed disk once $j$ is sufficiently
large, and the flows agree on overlaps. Apply Lemma~\ref{lem:split}
using \eqref{eq:hj}, then fix $B_1\ge2$ large enough to contain
the resulting projection disk in $|x|\le B_1$.
Fix an index of the subsequence large enough for the tube estimate
on this disk and for the conclusion of the lemma. Along the path obtained
for that index, $u$ tends to a zero of $h_j$ and \eqref{eq:tube}
forces $E\to0$. This limit in $B$ is a zero of the very same $V_j$.
Relative closedness places it in $M_j$, a contradiction.
\end{proof}

\section{Persistence in the projective plane}\label{sec:global}

In fixed degree one can choose representatives converging in the
finite-dimensional space of homogeneous coefficients, after local
normalization of the common scalar. The induced generators in any
fixed affine chart then converge with their derivatives on compact
sets. Equivalently, one can work with homogeneous triples modulo
radial terms, choosing representatives in a linear complement.
We first describe the possible Hausdorff limits.

\begin{lemma}\label{lem:haus}
Suppose $\F_j\to\F_0$ and $M_j$ are nonempty compact saturated
sets in the regular loci of $\F_j$. After extraction they converge
in Hausdorff distance to a nonempty compact $K$. Its regular part
is saturated for $\F_0$. No singularity of $\F_0$ in the
Poincar\'e domain and no saddle-node of $\F_0$ belongs to $K$.
\end{lemma}

\begin{proof}
Compactness of the hyperspace gives the limit. At a regular point
of $K$ take points of $M_j$ tending to it. Short local flows converge
and place the limiting plaque in $K$. Continuing through finitely
many flow boxes gives saturation at all regular points. At a
saddle-node apply Theorem~\ref{th:local} to $M_j$ intersected
with a fixed chart.

At a Poincar\'e point rotate time to put both eigenvalues in the
open left half-plane. A fixed linear change makes the Hermitian
part of the linearization strictly negative definite, by scaling
the off-diagonal entry in triangular form. The zero continues
uniquely by the implicit function theorem. In coordinates centered
at the continuing zero, on a common small ball we have
$d\|z\|^2/dt\le-c_0\|z\|^2$ for some $c_0>0$ by uniform
derivative convergence. If $M_j$ met a smaller fixed neighborhood,
it would contain the continuing zero by closedness.
\end{proof}

\begin{lemma}[Separatrices in a limit]\label{lem:chain}
Let $K$ be as in Lemma~\ref{lem:haus}. If a nondegenerate singularity
$q$ of negative real eigenvalue ratio belongs to $K$, then $K$
contains the closure of the global leaf of each smooth local analytic
separatrix at $q$. Consequently $K\cap E=\varnothing$.
\end{lemma}

\begin{proof}
Suppose such a leaf closure is not contained in $K$. By saturation
at regular points and closedness, $K$ misses the whole leaf.
Straighten this separatrix at $q$ to $v=0$.
The normal component of the limiting field is $v g(u,v)$ with
$g(0,0)\ne0$. After multiplying by a constant we have $g(0,0)=-1$.
Choose a bidisk on which $|g+1|<1/4$ and $q$ is the only
singularity of $\F_0$. For small $r>0$ the circle $|u|=r$, $v=0$
misses $K$. Choose $\delta>0$
so the closed box lies in the bidisk and the side $|u|=r$,
$|v|\le\delta$ misses $K$, hence also all large $M_j$.
On the box $\re(e^{i\theta}g)<-1/4$ for $|\theta|<\pi/3$.
For this fixed $\delta$, uniform convergence makes the rotated
nearby fields point inward on $|v|=\delta$, $|u|\le r$.
Since $q\in K$, take a point of $M_j$ in the interior for a fixed
sufficiently large $j$. Saturation keeps all its forward trajectories
for these angles in $M_j$. They cannot exit the box and exist for
all positive time by compactness. Lemma~\ref{lem:sector} applied to
the intersection of $M_j$ with the box gives a zero there, a
contradiction.

Lemma~\ref{lem:haus} excludes $E_0$. If $K$ misses $E_k$, the
first assertion excludes every point added in $E_{k+1}$.
\end{proof}

\begin{lemma}\label{lem:curve}
For a foliation of $\PP^2$ with isolated singularities the closure
of every regular leaf meets every projective algebraic curve.
In particular, so does every nonempty compact saturated set in
the regular locus. Suppose that a reduced irreducible
invariant curve $C$ has only nondegenerate foliation singularities
on it. At least one of them is in the Poincar\'e domain.
\end{lemma}

\begin{proof}
The intersection assertion is a special case of
\cite[Lemma~5]{CRe}. We give a direct polynomial proof.
Suppose a regular leaf closure $H$ misses $C=\{f=0\}$ of degree
$m$. The map
\[
   \Phi([X])=(X^\alpha/f(X))_{|\alpha|=m}
\]
is an embedding of the complement into affine space since its
projectivization is the Veronese embedding. Choose a polynomial $g$
vanishing at the images of all foliation singularities in this
complement but nonzero at the image of one regular point of $H$.
A product of affine linear forms suffices. Take $g=1$ if there
are no singularities outside $C$. The function
$|g(\Phi)|^2(1+\|\Phi\|^2)$ has a positive maximum on $H$, necessarily
at a regular point. Near that point it is strictly plurisubharmonic
as the squared norm of the immersion $\Psi=(g(\Phi),g(\Phi)\Phi)$.
Indeed one recovers $\Phi$ by division wherever $g(\Phi)\ne0$.
For a regular plaque parametrization $\gamma$ through the maximum,
$\Delta\|\Psi\circ\gamma\|^2=4\|(\Psi\circ\gamma)'\|^2>0$ there.
The plaque lies in $H$ by saturation at regular points, contradicting
the maximum principle.

For the second assertion suppose every foliation singularity on
$C$ has negative real eigenvalue ratio. We include the case of
no singularities in the contradiction. A curve singularity must
be a foliation singularity by the flow-box theorem. We use the
following local fact. At a singularity of negative real eigenvalue
ratio, every irreducible invariant analytic curve germ is smooth
and tangent to an eigenline, with at most one such germ per
eigenline. Indeed, take one such germ.
Its tangent line is invariant under the linear part, by invariance
of the tangent cone under the local flow. Diagonalize and take the
tangent as the $u$-axis, with eigenvalues $\lambda,\mu$ in that
order. Write a Puiseux graph $v=\phi(u)$ of order greater than
one, allowing the zero graph. In
\[
             F(u,\phi(u))\phi'(u)=G(u,\phi(u))
\]
the first nonintegral exponent $\gamma$ with nonzero coefficient
would give $\lambda\gamma=\mu$. Indeed, all preceding terms
have integral exponents and the nonlinear terms involving this
coefficient contribute only at higher order. Thus the graph is
smooth. Subtracting the equations for two distinct such graphs
with first difference at order $d$ similarly gives $d\lambda=\mu$.
Both equalities are impossible. The only possible singularities
of the curve are therefore transverse nodes.

This is the setting of the Camacho--Sad index formula with nodal
curves allowed (see \cite[Introduction]{Abate} for the history
and extensions to singular curves). We give the residue calculation
on the normalization of $C$. Choose a generic
linear form $h$ so that the line $h=0$ meets $C$ at $m$ distinct
regular points away from foliation singularities. For the rational
function $R=f/h^m$ use on each branch the differential
\begin{equation}\label{eq:res}
                \eta=\left.\frac{V(R)}{R}\right|_C d\tau,
                    \qquad d\tau(V|_C)=1 ,
\end{equation}
where $V$ is a local generator. In a common local trivialization
write $V(f)=kf$ by tangency to the reduced curve. Then
$V(R)/R=k-mV(h)/h$, regular away from $h=0$.
The reciprocal time form on a branch is meromorphic, and changes of
generator cancel. Thus \eqref{eq:res} defines a global meromorphic
differential. At each point over $h=0$ the polar term is
$-m\,dh/h$ on the branch, of residue $-m$ by transversality.
At a smooth point of $C$ that is a foliation singularity,
take $C=\{v=0\}$ locally and write
$V(v)=v(\mu+\cdots)$ and $V(u)|_{v=0}=\lambda u+O(u^2)$.
The residue is $\mu/\lambda<0$. A local unit in $R$ only adds
a regular logarithmic differential. At a node straighten both
branches. Since $R$ is a unit times $uv$, the two residues are
$1+\mu/\lambda$ and $1+\lambda/\mu$. Their sum is
\[
               2+\lambda/\mu+\mu/\lambda\le0 .
\]
The total sum is at most $-m^2$, contradicting the residue theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:open}]
In case (1), if the assertion fails take $\F_j$ failing $(\LC)$
with $\F_j\to\F_0$, and $M_j,K$ as in Lemma~\ref{lem:haus}.
Lemma~\ref{lem:chain} excludes all singularities from $K$. Thus
$K$ contains the closure of a regular leaf, which is impossible.

In case (2), fix $U$ as in the statement. Suppose some
$\F_j\to\F_0$ have regular leaf closures $H_j$ disjoint from
$\Sing(\F_j)\cap U$. Pass to a Hausdorff limit $K$.
Local generator convergence implies that any limit of singularities
of $\F_j$ belongs to $\Sing(\F_0)$.
Although $H_j$ can contain singularities outside $U$, it is saturated
at regular points. To spell out the flow argument of
Lemma~\ref{lem:haus}, take $p_j\in H_j$ tending to a regular point
$p\in K$. In a small chart about $p$ the generators are eventually
nonvanishing. For all sufficiently small complex times $t$, continuous
dependence gives $\varphi_j^t(p_j)\to\varphi_0^t(p)$ for their local
flows. The left side lies in $H_j$, hence the limit is in $K$.
These times parametrize a neighborhood in the leaf since the
generator at $p$ is nonzero. Thus for each regular leaf immersion
$i:L\to\PP^2$ of $\F_0$, the set $i^{-1}(K)$ is open in $L$.
It is also closed by continuity of $i$, so $K$ is saturated at
regular points.

Two local consequences still hold. First, $K$ misses $E_0\cap U$.
For each $e\in E_0\cap U$ choose a coordinate ball $B$ with
$\overline B\subset U$ and $\overline B\cap\Sing(\F_0)=\{e\}$.
For large $j$ the boundary is free of zeros. The set $H_j\cap B$
is relatively closed in $B$, locally saturated and disjoint from
all zeros of the local generator, since these are foliation
singularities. At a saddle-node, Theorem~\ref{th:local} gives a
fixed neighborhood $U_e\subset B$ missed by $H_j$ for large $j$.
At a Poincar\'e point, if $H_j$ met a sufficiently small fixed
neighborhood of $e$, the rotated flow of Lemma~\ref{lem:haus}
from such a point would stay in $H_j\cap B$ and converge to the
continuing zero. Closedness would put this zero in $H_j\cap U$.
No condition on $\partial U$ is used.

Second, if a saddle of negative real eigenvalue ratio in $U$ belongs
to $K$, the closure of each of its smooth separatrix leaves lies
in $K$. Indeed, take the box in the proof of Lemma~\ref{lem:chain}
inside $U$. A rotated trajectory starting in $H_j$ inside this box
cannot reach a zero in finite time by uniqueness. It therefore
remains in $H_j$ as long as it stays in the box. If a separatrix
leaf were missing, the sector argument would force a zero in
$H_j\cap U$, contrary to the choice of $H_j$.

Lemma~\ref{lem:curve} gives $H_j\cap C\ne\varnothing$, hence
$K\cap C\ne\varnothing$. There is a point of $C$ excluded from $K$.
Indeed any saddle-node on $C$
works, and in the absence of saddle-nodes the eigenvalue hypothesis
makes all points of $\Sing(\F_0)\cap C$ nondegenerate, so
Lemma~\ref{lem:curve} supplies a Poincar\'e point. In either case
we have a point of $E_0\cap U$, excluded by the first local
consequence.

By the flow-box theorem all singularities of $C$ are foliation
singularities. Hence $C\setminus\Sing(\F_0)$ is smooth and connected,
being the normalization minus finitely many points. It is locally a
plaque by invariance and closed in the regular locus, hence a full
leaf with closure $C$. If $K$ met this leaf it would contain $C$.

At any remaining singularity of $\F_0$ on $C$, both eigenvalues
are nonzero by hypothesis and exclusion of saddle-nodes. Their ratio
is negative real since the point is outside the Poincar\'e domain.
By Lemma~\ref{lem:curve} a branch of $C$ there is smooth and its
leaf closure contains the excluded point. This also shows that
$C\cap\Sing(\F_0)\subset E_1$. The second local consequence now
excludes these saddles from $K$, contradicting $K\cap C\ne\varnothing$.
\end{proof}

\begin{remark}[Why saddles on the curve matter]\label{rem:saddle-target}
In Theorem~\ref{th:open}\,\textup{(2)} one cannot generally replace
$C\cap\Sing(\F_0)$ by $C\cap E_0$. Consider
\[
       Q=(x(x+z),\,y(y-2z),\,0),\qquad C=\{y=0\},\quad D=\{x=0\}.
\]
In $z=1$ the four zeros are given by $x=0,-1$ and $y=0,2$.
On $z=0$ the three zeros are $[1:0:0],[0:1:0],[1:1:0]$.
Both lines $C,D$ are invariant. At $[0:0:1]$ the eigenvalues are $1,-2$,
at $[-1:0:1]$ they are $-1,-2$, and at $[1:0:0]$ they are $-1,-1$
in the chart $x=1$, where the generator is
$(y(y-1-3z),-z(1+z))$. Thus the hypotheses hold on $C$.
The line $D$ minus its three foliation singularities is a leaf
whose closure meets $C$ only
at the saddle $[0:0:1]$. A sufficiently small neighborhood of
$C\cap E_0$ misses this closure already for $\F_0$.
The closure meets $E_0$ off $C$, at $[0:2:1]$ and $[0:1:0]$,
with eigenvalues $1,2$ and $-1,-1$ in the charts $z=1$ and $y=1$,
respectively. This is consistent with Proposition~\ref{prop:target}.
The function $x^2y/((x+z)^2(y-2z))$ is a rational first integral.
On $z=1$ its logarithmic derivative along the field is
$2(x+1)+(y-2)-2x-y=0$.
\end{remark}

\begin{remark}
For persistence of $(\LC)$ alone, suppose a projective algebraic
curve $D$ satisfies $\Sing(\F_0)\cap D\subset E$ and the leaf through
each $x\in D\setminus\Sing(\F_0)$ has closure meeting $E$.
If persistence failed, Lemma~\ref{lem:curve} would force a limit $K$
as in Lemma~\ref{lem:haus} to meet $D$, contrary to
Lemma~\ref{lem:chain} and saturation. Neither invariance of $D$ nor
a separate assumption of $(\LC)$ for $\F_0$ is needed.
\end{remark}

\begin{proposition}[Location of a singularity]\label{prop:target}
Suppose $\F_0$ satisfies $(\LC)$ and $E=\Sing(\F_0)$. For every
open $U\supset E_0$ and all $\F$ sufficiently close to $\F_0$,
each regular leaf $L$ of $\F$ satisfies
\[
           \overline L\cap\Sing(\F)\cap U\ne\varnothing .
\]
In particular $E_1=E$ for $\F_0$.
\end{proposition}

\begin{proof}
This gives a second proof of Theorem~\ref{th:open}(1).
First work with $\F_0$. Suppose $H$, the closure of a regular leaf,
misses $E_0$. Since $E=\Sing(\F_0)$, every singularity in $H$
has negative real eigenvalue ratio. At each such point there are two transverse analytic
separatrices. Indeed, write the generator as $JZ+R(Z)$, with
$J=\operatorname{diag}(\lambda,\mu)$ and $R$ of order at least two.
For the first axis we use a Briot--Bouquet equation. Solve
$\lambda t Z'(t)=JZ(t)+R(Z(t))$ with $Z(t)=t e_1+O(t^2)$.
The inverses of $n\lambda I-J$, $n\ge2$, have uniformly bounded
norm, say by $C_0$ in the maximum norm. Both component series
are dominated coefficientwise in absolute value by the analytic
solution of $h=t+C_0 R_*(h)$ vanishing at zero, where $R_*$ sums
the absolute coefficients of both components by total degree.
This solution exists by the implicit function theorem since
$R_*(0)=R_*'(0)=0$.
Interchanging the axes gives the other separatrix. The local
Puiseux argument in the proof of Lemma~\ref{lem:curve} rules out
any further invariant analytic branch.

The next local step is the approximation argument of
\cite[Lemma~14]{CRo}. Compare also the proof of
\cite[Lemma~3.2]{Geh} for nonreal eigenvalue ratio.
Straighten the two branches to the axes. After a constant time
change we have $\dot u=u A$, $\dot v=v B_1$ with
$\re A>c>0$ and $\re B_1<-c$ in a small bidisk.
If points of $H$ off both axes tend to the origin, flow them
forward to $|u|=r$ for a fixed small $r$. Their $v$-coordinates
stay nonzero and tend to zero. A subsequence converges to a
regular point on the first axis which is not transversely isolated
in $H$, since the approaching points lie off its local plaque.
Reversing time gives such a point on the other axis.

A regular point $x\in H$ is transversely nonisolated if $x$
is an accumulation point of $H\cap T$ for one, equivalently every,
local transversal $T$ at $x$. This property propagates along a
leaf by local holonomy and saturation. Write $N$ for the set of
these points and $H'=\overline N\subset H$. In a flow box, $N$ is the product
of a plaque disk and the derived set of the transverse section of
$H$. Thus $N$ is relatively closed in the regular locus and the
regular part of $H'$ is saturated. If a singularity belongs to $H'$, then
points of $H$ off both axes approach it. Otherwise $H$ would lie
locally in the axes, where every regular point would be transversely
isolated. The preceding argument thus puts the closures of both
separatrix leaves in $H'$. Since $H'$ misses $E_0$,
induction shows that it misses $E$. Hence $H'$ contains no
singularities. If $H'$ were nonempty it would contain a whole
regular leaf and its closure, contradicting $(\LC)$.

At each regular point of $H$, shrink the transversal in a flow
box until it meets $H$ just at its center. By saturation the
intersection of $H$ with this smaller box is a single plaque.
Near every singularity in $H$ it lies in the two axes. Indeed,
off-axis points approaching the singularity would give transversely
nonisolated points on the axes by the flow argument above,
contradicting $H'=\varnothing$. It meets at least one punctured axis
since the singularity is approached by regular points of $H$.
Each punctured axis is connected and lies on one leaf. Thus $H$
contains every punctured axis that it meets and locally equals
the union of the corresponding axes. It is therefore a compact
analytic curve, algebraic by Chow's theorem. Each
irreducible component is invariant and its foliation singularities
are nondegenerate. Lemma~\ref{lem:curve} contradicts the exclusion
of $E_0$. This proves the assertion at $\F_0$ and also gives
$E_1=E$ by applying it to the separatrix leaves.

For persistence we only need the conclusion just obtained
that every regular leaf of $\F_0$ accumulates at a point of $E_0$.
We use the test-curve argument of
\cite[Lemmas~4--5 and Theorem~1]{CRe}. Fix a line $D$ missing
all singularities of $\F_0$ and hence of all sufficiently close
foliations. By Lemma~\ref{lem:curve}, every regular leaf closure of
each such foliation meets $D$.

For each $e\in E_0$ choose a small coordinate ball $B_e$ with
closure in $U$ inside a fixed affine chart. At a saddle-node use
$B=B_e$ in Theorem~\ref{th:local}. The zeros there are foliation
singularities since the generators have no common nonunit factor.
That theorem
and the contraction argument of Lemma~\ref{lem:haus} give smaller
neighborhoods in which every entering leaf of a nearby foliation
accumulates at a singularity in $U$. From every point of $D$ a
finite path in its $\F_0$-leaf enters one of these neighborhoods
by the first part. A finite chain of short local flows along the
path gives the same entry for nearby starting points and nearby
foliations. Compactness of $D$ makes the coefficient neighborhood
uniform. Finally a regular leaf closure meeting $D$ contains the
leaf through the intersection point and its closure. This proves
the assertion.
\end{proof}

\section{A quadratic family with a free coefficient}\label{sec:application}

\subsection{The quintic and the two endpoints}

Let $H=H_0(r,s,1)+c\Gamma(r,s,1)$. In $z=1$ the projective
generator is $(1+(1-H)r,1-Hs)$. At a zero put $t=H$. Then
$t\notin\{0,1\}$, $r=1/(t-1)$ and $s=1/t$. Along this conic
$\Gamma$ vanishes and we obtain the monic quintic
\begin{equation}\label{eq:P}
\begin{aligned}
 P(t)&=t^2(t-1)^2\left[t-H\left(\frac1{t-1},\frac1t\right)\right]\\
     &=(t-n)t^2(t-1)^2+a t^2-b(t-1)^2\\
     &\hspace{12mm}{}-\ell_0 t^2(t-1)-m_0 t(t-1)^2 .
\end{aligned}
\end{equation}
The first expression is interpreted by cancellation. Conversely
for $P=t^5+\sum_{j=0}^4p_jt^j$ we recover
\begin{equation}\label{eq:inverse}
\begin{gathered}
 a=P(1),\qquad b=-P(0),\qquad n=-2-p_4,\\
 m_0=2b-p_1,\qquad \ell_0=1+2n-p_3-m_0 .
\end{gathered}
\end{equation}
These formulas match the coefficients of degrees five, four and
three, the value and derivative at zero, and the value at one.
These data determine $P$.

For an isolated zero, its length means the dimension of the local
holomorphic algebra modulo the two generator components.
Each affine zero has the length of the corresponding root of $P$.
Indeed in the local system
\[
             1+(1-t)r=0,\qquad 1-ts=0,\qquad t-H=0
\]
one can eliminate $t$ or eliminate $r,s$ with determinant
$t(t-1)\ne0$. In the second elimination the last equation is $P$
times a unit.

On $z=0$ the binary form is $-ar^2+crs+bs^2$. The conic
$[t:t-1:t(t-1)]$ reaches this line at $t=1,0$. For $c\ne0$
and a root there of $P$, the singularity has length
$1+\operatorname{ord}_t P$ at that endpoint. To see the extra
one, in the charts $(r,s,z)=(1,u,v)$ and $(u,1,v)$ respectively
write $(F,G)$ for the local field in $(u,v)$. Direct substitution
gives
\[
\begin{array}{c|c|c|c}
 & F & u_* & G(u_*,v)\\ \hline
 r=1 & -v(1+v)(u-u_*) & v/(1+v)& -P(1+v)/(1+v)^2\\[2pt]
 s=1 & v(1-v)(u-u_*) & v/(v-1)& -P(v)/(v-1)^2 .
\end{array}
\]
At either relevant origin $G_u=c$. On solving $G=0$, the
difference $u-u_*$ equals $G(u_*,v)$ times a unit. The factor
$v$ in $F$ gives the asserted length. For fixed $P$ and $c\ne0$
the singular length at each root of $P$ is independent of $c$.
It equals the root multiplicity away from $0,1$ and exceeds it
by one at either endpoint. For fixed $P$ the two binary roots
are distinct for all large $|c|$ since $c^2+4ab\ne0$ eventually.
We impose no discriminant condition on moving coefficients in
Theorem~\ref{th:bound}.

\subsection{The limiting foliation}

Take $c=\eps^{-3}$, with any choice of cube root, and make the
invertible projective change
\[
       r=\eps V+\eps^2 U,\qquad s=\eps V,\qquad z=Z .
\]
Apply its inverse to the vector components and multiply the
resulting field by $\eps$. Indeed $\dot U=(\dot r-\dot s)/\eps^2$
and $\dot V=\dot s/\eps$ before the last multiplication. The result is
\begin{equation}\label{eq:scaled}
 \widetilde Q_\eps=
 (VZ+\eps UZ,\ Z^2,\ V^2-UZ+\Delta_\eps),
\end{equation}
where the full error is
\begin{equation}\label{eq:error}
\begin{aligned}
 \Delta_\eps={}&\eps UV+\eps^3(b-a)V^2
             -2a\eps^4 UV-a\eps^5 U^2\\
           &+\eps^2(\ell_0+m_0)VZ+\eps^3\ell_0 UZ+\eps nZ^2 .
\end{aligned}
\end{equation}
In particular the large terms in $a,b$ and in $\ell_0,m_0$ can
cancel at their respective leading orders.

The reference triple is
\[
                   Q_*=(VZ,Z^2,V^2-UZ).
\]
Its only projective singularity is $p=[1:0:0]$. On $Z=0$ the
condition is $V^2=0$. On $Z=1$, proportionality with multiplier
$h$ gives $1=hV$, $V=hU$, hence $U=V^2$ and $h=V^2-U=0$,
a contradiction. With $U=1$, $u=V/U$, $v=Z/U$ the field is
\begin{equation}\label{eq:model}
                F=v(v-u^2),\qquad G=u^2-v-u v^2 .
\end{equation}
Its eigenvalues are $0,-1$. Since $F+vG=-uv^3$ and $G=0$
gives $v=u^2+O(u^5)$, the length is seven. The projective
zero set being finite, there is no divisorial factor, and the
foliation has degree two.

For $T(U,V,Z)=(Z,-V,-U)$ and
$Q_4(x,y,z)=(xz+y^2,-x^2,xy)$,
\begin{equation}\label{eq:conjugate}
                 Q_4(TX)=T Q_*(X).
\end{equation}
Indeed both sides are $(V^2-UZ,-Z^2,-VZ)$. This identifies
the precise case of \cite{K} used here. By Appendix~\ref{sec:limit}
the limit satisfies $(\LC)$.

\begin{proof}[Proof of Theorem~\ref{th:bound}]
By Theorem~\ref{th:open}(1), $(\LC)$ holds on a coefficient
neighborhood of $Q_*$. All sufficiently close triples have only
isolated projective singularities. In fact their zeros lie in a small
affine neighborhood of $p$ by compactness of its complement.
A positive-dimensional projective algebraic component could not
lie in that chart. Thus these triples stay in degree two.

Put $\sigma=D/|c|$ and suppose $\sigma\le1$. Then
$|\eps|\le\sigma^{1/3}\le1$ and
\[
\begin{aligned}
 |\eps^3(b-a)|&\le\sigma,&
 |\eps^4a|&\le\sigma^{4/3},&
 |\eps^5 a|&\le\sigma^{4/3},\\
 |\eps^2(\ell_0+m_0)|&\le\sigma^{2/3},&
 |\eps^3\ell_0|&\le\sigma,&
 |\eps n|&\le\sigma^{1/3}.
\end{aligned}
\]
Equations \eqref{eq:scaled}--\eqref{eq:error} therefore place
$\widetilde Q_\eps$ in that one neighborhood for all sufficiently
small $\sigma$, uniformly in the parameters and the phase of
$\eps$. Taking $C_*\ge1$ large enough and undoing the projective
change proves the result.
\end{proof}

\begin{corollary}\label{cor:compact}
For each compact subset of the space of monic complex quintics
there is one threshold for $|c|$ above which every associated
foliation satisfies $(\LC)$.
\end{corollary}
\begin{proof}
Use \eqref{eq:inverse} and boundedness of \eqref{eq:weight} on
the given compact set. No minimum root separation occurs.
\end{proof}

\begin{remark}[Strict gain from cancellation]\label{rem:gain}
Estimating the original coefficients separately would give the weight
\[
 D_0=\max\{1,|a|,|b|,|\ell_0|^{3/2},|m_0|^{3/2},|n|^3\}.
\]
We have $D\le2^{3/2}D_0$. For the example in the introduction
$|c|/D_0=c^{-1/5}\to0$ whereas $|c|/D=c^{1/10}\to\infty$.
Thus no change of a fixed positive multiplier in the condition
using $D_0$ recovers the full range of Theorem~\ref{th:bound}.
This compares two sufficient tests and says nothing about necessity.
\end{remark}

\section{Comparison with analytic unfoldings}\label{sec:comparison}

We record why a generic analytic unfolding is relevant even though
the large parameter in \eqref{eq:family} moves along a single
complex curve for fixed $P$. The calculation is independent of
the proofs of all three main theorems.

\begin{proposition}\label{prop:unfold}
Let $\mathbf m=(U^2,UV,UZ,V^2,VZ,Z^2)$ and set
\[
           Q_\eta=Q_*+(0,\eta\cdot\mathbf m,0),\qquad \eta\in\C^6 .
\]
This family gives local parameters for the six free coefficients
of the centered monic degree seven polynomial of zeros at $p$.
Every homogeneous quadratic triple sufficiently near $Q_*$ is
obtained from this family by a projective coordinate change, a
constant multiplier and addition of a radial term, all close to
their identity choices.
\end{proposition}

\begin{proof}
In \eqref{eq:model} only $F$ changes, by $\eta\cdot\mathbf m(1,u,v)$.
On $G=0$ the graph is $v=\psi(u)=u^2-u^5+O(u^8)$. Restrict the
first component to this graph. Its six derivatives with respect
to the parameters, modulo $u^6$, are
\[
                  1,\quad u,\quad u^2-u^5,\quad u^2,\quad u^3,
                  \quad u^4 .
\]
They form a basis. In Weierstrass preparation the derivative of
the unit times the initial polynomial is zero modulo $u^6$.
Multiplication by the initial unit is invertible there, and the
first variation of a translation eliminating the degree six term
is a multiple of $u^6$. Hence the six centered coefficients are
local coordinates by the inverse function theorem. This is the
genericity test following \cite[(3.3)]{RT} with their $k=6$. The test
is unchanged by a fixed invertible change of the slow coordinate
or multiplication by a unit. Infinitesimally a parameter-dependent
change of that coordinate only adds a multiple of the derivative
of the original function, which vanishes modulo $u^6$.

For the second assertion consider the map into the space of
eighteen coefficients
\[
 (M,L,s,\eta)\longmapsto
 (1+s)(I+M)Q_\eta((I+M)^{-1}X)+L(X)X,\qquad M_{33}=0 ,
\]
where $L$ is a linear form. The derivative at zero is
\[
 M Q_*-DQ_*(X)MX+sQ_*+L(X)X+(0,\eta\cdot\mathbf m,0).
\]
To see that its kernel vanishes, write
\[
 M=\begin{pmatrix}a&b&c\\d&e&f\\g&h&0\end{pmatrix},
 \qquad L=lU+mV+nZ ,
\]
using letters local to this calculation. The first and third
components in the indicated monomial order give the two zero rows
\[
\begin{pmatrix}
 l&m-g&n-c-d&c-h&a-e+s&b-f\\
 g&h-2d&a+l-s&s-2e&g-2f+b+m&h+c+n
\end{pmatrix}.
\]
Thus $l=g=m=0$, $c=h=2d$, $n=3d$ and $7d=0$.
Next $b=f=0$ and $a=s=2e$ with $3e=0$.
The second component now forces $\eta=0$.
The source and target both have dimension eighteen, so the analytic
inverse function theorem applies.
\end{proof}

In particular the simple-root part of the quadratic application
also admits a route via \cite[Theorems~4.12 and~6.4]{RT}.
The parameter-dependent changes above are close to the identity.
A uniform local exclusion in the six-parameter family transfers
to the corresponding triples after shrinking the two neighborhoods.
Here a simple zero of the reduced equation is precisely a simple
projective singularity, by elimination of $G$. For fixed $P$ with
simple roots and $P(0)P(1)\ne0$, all seven points are simple for
large $|c|$ by Section~\ref{sec:application}. The Hausdorff limit
argument of Lemma~\ref{lem:haus} then applies with this exclusion
at the sole limiting point. The calculation does not parametrize
arbitrary nearby holomorphic germs. For multiple roots we use the
estimates of Sections~\ref{sec:roots} and~\ref{sec:local} directly,
without requiring any uniformity beyond the simple-root locus from
the cited sector construction.

\appendix
\section{The single limiting model}\label{sec:limit}

For completeness we give the required case of \cite[Theorem~1]{K},
using the moving disk argument there with a direct maximum principle
at the last step. This argument uses neither persistence nor a
classification of all one-singularity foliations.

\begin{proposition}\label{prop:limit}
Every regular leaf of $Q_4=(xz+y^2,-x^2,xy)$ on $\PP^2$
accumulates at $[0:0:1]$.
\end{proposition}

\begin{proof}
By \eqref{eq:conjugate} this is the only singularity. Suppose that
$M$ is a nonempty compact saturated set avoiding it. The set meets
$y=0$ by the maximum principle in Lemma~\ref{lem:curve}.
Project from the singular point to $[x:y]$. In $y=1$ the coordinates
$u=x/y$, $v=z/y$ give
\begin{equation}\label{eq:D}
            \dot u=D_1=1+uv+u^3,\qquad \dot v=u+u^2v .
\end{equation}

\medskip\noindent\textit{Transversality on a closed arc.}
At real $u<0$, the equation $D_1=0$ forces $v$ real and gives
$\dot D_1=-u^5>0$. In fact $M$ contains no real point with
$u<0$ and $D_1\le0$. From such a point follow real time backwards.
Then $D_1<0$ and $u$ increases as long as $u<0$, since at a
zero of $D_1$ the backwards crossing has negative derivative.
While $u$ is between its initial value and zero, $v$ is bounded
on $M$, as otherwise $M$ would contain $[0:0:1]$.
Consequently $D_1>0$ uniformly for real $u$ sufficiently close
to zero on this bounded real portion. The backwards orbit stays
in a compact part of $u<0$ for all backwards time. Its limit
set has constant $u$ by monotonicity. Invariance would force
$D_1=0$ there, contrary to $\dot D_1>0$.

Thus $D_1$ never vanishes on $M$ over $-\infty<u\le0$ real,
including points with complex $v$. At the endpoint $s=y/x=0$
the other chart, $w=z/x$, gives $\dot s=-1$. Here $w$ stays
bounded on $M$ near $s=0$, since $[0:0:1]\notin M$. Starting from
any $[1:0:w_0]\in M$, one can lift the entire closed base arc
along its leaf. Indeed the derivative of the projection on
the leaf is invertible on the compact part of $M$ over the arc.
Lifting a smooth parametrization by this inverse gives a smooth
ordinary differential equation near that compact set. Saturation
keeps the lift in $M$ and compactness ensures continuation through
both endpoints.

\medskip\noindent\textit{The moving disk.}
Parametrizing the lifted arc by $t=-u$ gives
\[
 \frac{dv}{dt}=\frac{t(1-tv)}{1-tv-t^3},\qquad
 v(0)\text{ finite},\qquad -v(t)/t\longrightarrow w_0
                                      \quad(t\to\infty).
\]
Put $e=t^{-3}$, $Z=1+v/t^2-e$ and $b=3/(3+e)$. Here
$Z=-D_1/t^3\ne0$. With prime denoting $d/d\log t$, we get
\begin{equation}\label{eq:disk}
                    Z'=3+e-2Z-1/Z,\qquad b'=3b(1-b).
\end{equation}
The function $H=|Z|^2-b\re Z$ is positive for small positive $t$.
At $H=0$ write $X=\re Z$. Then $|Z|^2=bX$, $X>0$.
Using \eqref{eq:disk} and $3+e=3/b$ we obtain
\[
 H'=2\re(\bar Z Z')-b'X-b\re Z'
    =\frac{X}{b}(1-b)(2+2b-3b^2)>0
                  \qquad (0<b<1).
\]
This rules out a first zero. Since $Z=1-w_0/t+o(1/t)$ and
$b=1+O(t^{-3})$, we have $tH\to-\re w_0$, so $\re w_0\le0$.

\medskip\noindent\textit{Closing the argument.}
For each cube root $\zeta$ of unity the matrix
$R=\operatorname{diag}(1,\zeta,\zeta^2)$ satisfies
$Q_4(RX)=\zeta^2 RQ_4(X)$. Apply the same inequality to $RM$.
We obtain $\re(\zeta^2 w_0)\le0$ for all three roots. These three
real numbers sum to zero, forcing $w_0=0$. Thus $M$ meets $y=0$
only at $q=[1:0:0]$, transversely to the foliation.

A small flow box at $q$ with transversal $y=0$ meets $M$ in
a single plaque. On that plaque $z/y=w/s$ extends holomorphically
at $q$ since $s$ is a local coordinate and $w(q)=0$. Hence $z/y$
extends continuously to $M$ and is holomorphic along its plaques.
At a maximum of its modulus it is constant on a plaque, which
therefore lies in some line $z=\kappa y$. Tangency would force
$Q_4(z-\kappa y)=xy+\kappa x^2$ to vanish identically on this
line, an impossibility.
\end{proof}

\end{document}